\documentclass[12pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,booktabs}
\definecolor{ink}{HTML}{152C44}
\definecolor{teal}{HTML}{006B63}
\definecolor{soft}{HTML}{E8F4F0}
\definecolor{muted}{HTML}{4E6170}
\usepackage[colorlinks,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={A degree threshold for local antimagic total colorings of nearly complete joins}}
\newcommand{\lat}{\chi_{\mathrm{lat}}}
\newcommand{\sect}[1]{\par\noindent{\color{teal}\sffamily\bfseries\Large #1\par}\smallskip}
\newcommand{\subh}[1]{\par\smallskip{\sffamily\bfseries\large\color{ink}#1\par}\nobreak}
\newcommand{\lbl}[1]{\textcolor{teal}{\sffamily\bfseries #1}}
\newcommand{\panel}[1]{\par\smallskip\noindent\begingroup\setlength{\fboxsep}{10pt}\colorbox{soft}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\folder}{https://github.com/FlareZ123/sniper/blob/4788a2422fa3df74edae024717278d3bb357ccd3/problems/lau-lat-high-connectivity/im-results}
\newcommand{\byline}{Ran Liang}
\newcommand{\paperTitle}{A degree threshold for local antimagic total colorings of nearly complete joins}
\hypersetup{pdfauthor={\byline},pdfsubject={Graph labeling, near-complete joins and local antimagic total colorings},pdfkeywords={05C78, local antimagic total labeling, bipartite graph, join, chromatic number}}
\newcommand{\heading}[2]{\pdfbookmark[1]{#1}{#1}\sect{#2}}
\newcommand{\dsp}{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\newcommand{\smallbody}{\fontsize{11.5}{13.8}\selectfont\dsp}
\newcommand{\regbody}{\normalsize\dsp}
\begin{document}
\color{ink}
\regbody
\pdfbookmark[1]{Main result}{main}
{\fontsize{21}{25}\selectfont\bfseries \paperTitle\par}
\ifx\byline\empty\else\smallskip{\large\byline\par}\fi
\smallskip

{\small\textbf{Abstract.} Join an arbitrary graph $H$ on $h\ge 3$ vertices to an independent set $Y$ of size $n$ and delete any $D$ cross edges. Under explicit size conditions, we prove that the local antimagic total chromatic number equals $\chi(H)+1$ if and only if every vertex of $Y$ retains at least $\lfloor h/2\rfloor$ neighbors. The construction realizes any prescribed optimal coloring of $H$ by consecutive weights. We also determine the exact minimum for $3\le h\le5$ under the same conditions, including graphs with isolated vertices.\par}
\smallskip
\subh{The problem}
A total labeling of a finite simple graph $G$ assigns the integers from $1$ to $|V(G)|+|E(G)|$ bijectively to its vertices and edges. The weight of a vertex is its label plus the labels of all incident edges. We require adjacent vertices to have different weights. The minimum number of distinct weights is the local antimagic total chromatic number $\lat(G)$~\cite{LSS}.

Lau~\cite[Problem 3.1]{I} asks which bipartite graphs admit just two weights. We give a criterion for graphs obtained from a sufficiently unbalanced complete bipartite graph by deleting prescribed edges. The criterion extends to a graph with arbitrary edges inside its smaller part.

\subh{Main result}
Let $G$ be obtained from the join of a graph $H$ on $h\ge3$ vertices and an independent set $Y$ of size $n$ by deleting $D$ cross edges. Call $H$ the core. Set $q=\chi(H)$, $t=h+1$ and $B=\max\{h,D\}$.
\panel{\lbl{Theorem 1.} Suppose
\[
 n\ge 2^{22} h B,\qquad tn\ge256(D+1)^2. \tag{1}
\]
Then $\chi(G)=q+1$, and
\[
 \lat(G)=q+1\quad\Longleftrightarrow\quad
 \min_{y\in Y}\deg_G(y)\ge\lfloor h/2\rfloor .
\]
More precisely, let $z$ count the isolated vertices in $Y$ and $u$ count the \emph{distinct positive degrees} in $Y$ below $\lfloor h/2\rfloor$. Then
\[
 q+1+\max\{z,\mathbf{1}_{u>0}\}
 \ \le\ \lat(G)\ \le\ q+1+z+u .
\]
For every proper coloring $\gamma:V(H)\to\{0,\ldots,q-1\}$, there is a labeling with at most $q+1+z+u$ weights such that the weight of every core vertex $v$ is $W+\gamma(v)$ for some common integer $W$.}

The two size assumptions are sufficient. We make no claim that their constants are optimal. Section 7 gives cases of equality in the lower bound, including the entire range $3\le h\le5$.

\newpage
\smallbody
\heading{Lower bounds}{1\enspace Why the threshold is necessary}
Since $n>D$, some vertex of $Y$ sees the entire core. This gives $\chi(G)\ge q+1$, and a single new color on $Y$ attains equality. Write
\[
 b=h+|E(H)|\le ht/2,\qquad N_*=|V(G)|+|E(G)|=tn-D+b .
\]
Each core vertex sees at least $n-D$ cross edges. By (1), $D<n/2$ and $n>16t^2$, since $t\le4h/3$. Every core weight therefore exceeds
\[
 (n-D)^2/2>n^2/8>2t^2 n\ge tN_* .
\]
Every outside weight is at most $tN_*$. Thus the core needs at least $q$ weights, disjoint from all outside weights.

The $tn-D$ labels contributing to the weights on $Y$ occur there exactly once. Their sum gives the following bound on the average outside weight $\bar w$.
\[
 \bar w\ge\frac{(tn-D)(tn-D+1)}{2n}
 >\frac{t^2n-2tD}{2}>\frac{t-1}{2}N_* .
\]
The last step uses $tn-2tD>(t-1)b$, a consequence of $n>2D+b$. A vertex below the threshold uses at most $(t-1)/2$ labels, so it weighs less than $\bar w$. Isolates have pairwise distinct weights below $\bar w$. At least one vertex reaches or exceeds the average. This proves the lower bound and the forward implication in Theorem 1.

\heading{Column sums}{2\enspace Organizing the outside weights}
Give the $z$ isolates the largest $z$ labels. Set $N=N_*-z$. Since $z\le D$, (1) gives two estimates used throughout the construction.
\[
 N\ge tn-2D\ge128(D+1)^2,\qquad N\ge2^{25} B. \tag{2}
\]
For the second inequality use $ht\ge12$ and $tn-2D\ge(12\cdot 2^{22}-2)B$.

For each nonisolated $y\in Y$, make a column of $t-d$ slots for its own label and its incident edge labels, where $d=h-\deg_G(y)$. The other $b$ slots are for the core. Put $k=\lfloor t/2\rfloor$ and let $A$ be the sum of $d$ over deficient columns only, as defined below. Set $S=N+1-A-\varepsilon$ and $C=S/2$. Choose $\varepsilon$ to make $S$ even, from $\{0,1\}$ for even $t$ and $\{1,2\}$ for odd $t$.
\[
\begin{array}{lccc}
\toprule
\text{Column} & \text{Missing edges} & \text{Slots} & \text{Target sum}\\
\midrule
\text{Full} & d=0 & t & tC\\
\text{Deficient} & 1\le d\le k & t-d & tC\\
\text{Short} & k<d<h & t-d & (t-d)C\\
\bottomrule
\end{array}
\]
A column is full or deficient precisely when its vertex has degree at least $h-k=\lfloor h/2\rfloor$. The short columns give $u$ different sums. Every column keeps the positions of its missing edges throughout the proof.

\subh{Plan of the construction}
First compensate for the missing slots in deficient columns. Then reserve pairs of full columns in which an exchange can raise the weight of a single core vertex by a chosen amount. We will assign the remaining labels so that the available increases suffice to reach all the prescribed core weights.

\newpage
\smallbody
\heading{Deficient columns}{3\enspace Filling the deficient columns}
The labels below $S$ are $C$ and the ordinary pairs $\{x,S-x\}$ of indices $1\le x<C$. There are $A+\varepsilon$ high labels starting at $S$. We defer every unrestricted choice of ordinary pairs until all special labels have been reserved.

\subh{Pairs with prescribed deficits}
The constructions below request pairs of sum $S-J$ for positive integers $J$. For a nonempty list of requests, start at $x_0=A+1+\sum J$. From the current $x$, take $S-x$ and $x-J$, then replace $x$ by $x-J$. The indices decrease strictly to $A+1$. Each intermediate index contributes both labels in successive requests. Reserve the two remaining labels $x_0$ and $S-(A+1)$ for the core. For an empty list reserve nothing.

In both cases below $\sum J\le A(A+1)/2$. Thus the indices lie in $[A+1,(D+1)^2]$, with $(D+1)^2\le N/128$ by (2).

For example, if $A=3$ and the requests are $J=1,5$, the successive indices are $10,9,4$. We use $(S-10,9)$ and $(S-9,4)$. The intermediate index $9$ is exhausted and the labels $10,S-4$ remain for the core.

\subh{Odd $t=2k+1$}
Reserve $S$ for the core and also $S+A+1$ if $\varepsilon=2$. Process deficient columns in nondecreasing order of $d$, assigning consecutive groups of $d$ indices from $1,\ldots,A$. For a group of sum $J$, use the labels $S+j$ for its indices $j$, then $C-J$ and $k-d$ ordinary pairs. These $t-d$ labels sum to $tC$. Successive sums $J$ increase strictly because the indices increase and group sizes never decrease.

For each group use a separate full column containing $C+J$, a requested pair of sum $S-J$ and $k-1$ ordinary pairs. Its sum is also $tC$. The total requested deficit is $A(A+1)/2$. The indices $C-J$ are distinct and lie above $N/128$ since $J\le N/128$ and $C\ge(N-D-1)/2$.

\subh{Even $t=2k$}
If $\varepsilon=1$, reserve $N$ for the core. The high labels available are $S+j$ for $0\le j<A$. Suppose $s$ columns are tight, meaning $d=k$. Each needs $k$ labels of sum $kS$. For $1\le i\le s$, give tight column $i$ the labels $S+x$ for the following signed offsets $x$.

\textbf{Even $k$.} Use $k/2$ opposite pairs per column, taking magnitudes $1,\ldots,sk/2$ in order across columns.

\textbf{Odd $k$.} Begin with $i,s+i,-(s+2i)$. Add $(k-3)/2$ opposite pairs per column, using consecutive magnitudes starting at $3s+1$ across the columns.

Each list sums to zero. Positive offsets are distinct, as are negative offsets. For $s>0$ the largest positive offset is $sk/2$ if $k$ is even, $2s$ if $k=3$, and $3s+s(k-3)/2=s(k+3)/2$ if $k\ge5$ is odd. Each is at most $sk-1\le A-1$. All negative offsets have magnitude at most $sk\le A$.

\newpage
\smallbody
\subh{Completing the even case}
Give every remaining deficient column $d$ unused high labels. If their offsets sum to $J>0$, add a requested pair of sum $S-J$ and $k-d-1$ ordinary pairs. For $J=0$ add $k-d$ ordinary pairs instead. In each case the $2k-d$ labels sum to $kS$.

Each negative offset $-x$ used $S-x$, leaving its partner $x$ free. If there are $m$ such offsets, the tight columns used $sk-m$ high labels and the remaining deficient columns used $A-sk$. This leaves exactly $m$ high labels. For each partner $x$ put $x$ and one such high label $S+j$ in a fresh full column with a requested pair of sum $S-(x+j)$ and $k-2$ ordinary pairs. The small indices $x\le A$ avoid the deficit sequence. The total deficit is $A(A-1)/2$, since the tight columns' positive offsets sum to the magnitudes of their negative offsets.

For either parity we used at most $D$ full columns as helpers. We reserved at most $\varepsilon+2$ core positions. This is at most $b$, since odd $t$ requires $h\ge4$ and even $t$ requires $h\ge3$.

\heading{Adjusting the core}{4\enspace Independent adjustments at the core}
Paired columns and vertex--edge swaps occur in \cite[Secs.~3--4]{A7}. Related constructions give monotone single-vertex increases~\cite[Secs.~3.2--3.3]{A64} and signed adjustments~\cite[Sec.~5]{A14}. We need a list of increments that works for either parity of $t$ without changing any adjacency.

Put $L=\lfloor N/64\rfloor$ and let $P$ be the largest power of two at most $N/256$. For each core vertex $v$ reserve two fresh full columns for each increment $\delta$ in
\[
 1,2,4,\ldots,P/2,\quad\underbrace{P,\ldots,P}_{2048 B\ \mathrm{copies}}.
\]
In each column a core row holds the label of the corresponding cross edge. The outside row holds the label of the outside vertex. In each pair of columns the first two rows will correspond to $v$ and the outside vertex. Swapping their entries in the first column raises only the weight of $v$, by $\delta$. Before swaps each core row must sum to a value in $[S-2,S+2]$.

\subh{Even $t$}
Put $p=1$ unless $\delta=1$, when $p=2$. Take four fresh indices $a,a+\delta,a+p,a+\delta+p$ in $[1,L]$. Choose two distinct core vertices $v',v''$ other than $v$.
\[
\begin{array}{lcc}
\toprule
\text{Row}&\text{First column}&\text{Second column}\\
\midrule
v & a & S-a-p\\
\text{Outside}&a+\delta&S-a-\delta-p\\
v'&S-a&a+p\\
v''&S-a-\delta&a+\delta+p\\
\bottomrule
\end{array}
\]
The four indices are distinct since $p\ne\delta$. The four entries in each column sum to $2S$. The two upper rows sum to $S-p$ each and the other two to $S+p$ each.

\newpage
\smallbody
\subh{Odd $t$}
Choose unused pairs with indices $C-a,C-a-\delta,C-2a-\delta$, where $1\le a$ and $2a+\delta\le L$. Place the triple
\[
 (C+a,\ C+a+\delta,\ C-2a-\delta)
\]
in the rows $v$, outside and $v'$ of the first column, where $v'\ne v$ is another core vertex. Replace each entry $x$ by $S-x$ in the corresponding row of the second column. Both triples sum to $3C$ and each row sums to $S$.

\subh{Remaining rows in either construction}
Group them in twos. For two fresh consecutive indices $x,x+1$ from $[1,L]$, place $(x,S-x)$ in the first column and $(S-x-1,x+1)$ in the second. Each column now sums to $tC$. The two row totals are $S-1$ and $S+1$. In either construction the swap preserves every column sum and changes just one cross-edge label.

\heading{Availability of labels}{5\enspace Availability of labels}
\subh{Counting the adjustment columns}
The number of pairs of columns required in Section 4 is $R=h(\log_2 P+2048 B)$. At $n_0=2^{22}hB$ we have
\[
 2\log_2 n_0\le 44+4\log_2 B\le1024B=n_0/(4096h).
\]
Since $(\log n)/n$ decreases for $n\ge n_0$ and $P\le N\le n^2$, we obtain
\[
 R\le n/4096+n/2048<n/1024.
\]
At most $D$ vertices of $Y$ fail to see the entire core, and at most $D$ full columns were used as helpers. Thus at least $n-2D>2R$ full columns are available.

\subh{Counting the pair indices}
Section 3 uses at most $D$ small partners or central offsets and has at most $2D$ deficit requests, which occupy at most $2D+1$ indices. Each pair of adjustment columns costs exactly $t$ indices. Hence the number of unavailable indices never exceeds
\[
 U=3D+1+tR\le 3D+1+(N+2D)/1024<N/800,
\]
using $tn\le N+2D$ and $N\ge 2^{25}B$. From $P\le N/256$ and (2),
\[
 \begin{aligned}
 L-P-2&\ge 3N/256-3>4U,\\
 \lfloor(L-P)/2\rfloor&\ge 3N/512-2>3U,\\
 L-1&\ge N/64-2>2U.
 \end{aligned}
\]
These left sides bound the numbers of candidate starts from below for the even case, the odd case and the consecutive pairs, respectively. Each required index is an injective affine function of the start. One occupied index therefore excludes at most four, three or two starts, respectively, even for the index $C-2a-\delta$ of slope $-2$. An admissible choice always remains.

\newpage
\regbody
\heading{Filling the remaining slots}{6\enspace Filling the remaining slots}
\subh{Columns of odd size}
Each short column and each untouched full column must have average label $C$. Suppose $2r+\eta$ of them have odd size, where $\eta\in\{0,1\}$. Except for $C$, all unused labels come in ordinary pairs. All deferred gaps in the deficient and helper columns have even size. If $c$ core positions remain, we therefore have
\[
 c+\eta\equiv1\pmod 2.
\]
For $\eta=0$ put $C$ in the core, where $c\ge1$. For $\eta=1$ put $C$ in one odd column. The other $2r$ odd columns each have at least three slots. If $r=0$ skip the triple construction.

\subh{A permutation with distinct index sums}
For $0\le i<r$ put
\[
 a_i=L+r+1+i,\qquad b_i=L+2r+1+\pi(i).
\]
For odd $r$ take the cyclic shift by $\lfloor r/2\rfloor$ on $0,\ldots,r-1$. For even $r$ fix $0$ and cyclically shift $1,\ldots,r-1$ by $\lfloor(r-1)/2\rfloor$. These rules define $\pi$.

On a shifted interval of length $2m+1$, the sums of the local zero-based indices before and after the shift are $2j+m$ for $j\le m$ and $2j-m-1$ for $j>m$. They increase by two in each part and have opposite parities across parts. An interval starting at $1$ adds two to these sums and leaves the fixed sum zero separate. Thus the sums $i+\pi(i)$ are distinct and at most $3r/2+1$.

\subh{Fitting the triples between the reserved indices}
For each $i$ use $(C+a_i,C+b_i,C-a_i-b_i)$ in one column and its entrywise complement in another. The three offset lists $a_i,b_i,a_i+b_i$ have no repeats. Their ranges are disjoint, since $\max a_i=L+2r<\min b_i$ and $\max b_i=L+3r<2L+3r+2\le\min(a_i+b_i)$.

All offsets exceed $L$. To verify the upper bound, write
\[
 a_i+b_i\le 2L+9r/2+3,\qquad
 \Delta=(C-L)-(2L+9r/2+3).
\]
For odd $t\ge5$ we have $r\le n/2\le(N+2D)/10$. For even $t$ only short columns contribute, so $r\le D/2$. Using $C\ge(N-D-1)/2$ and $L\le N/64$ gives
\[
 \Delta\ge
 \begin{cases}
 N/320-7D/5-7/2 & (t\text{ odd}),\\
 29N/64-11D/4-7/2 & (t\text{ even}).
 \end{cases}
\]
Both expressions are positive by (2), including the tightest estimate at $t=5$. The new indices are $C-a_i$, $C-b_i$ and $C-a_i-b_i$, all strictly in $(L,C-L)$. Earlier reservations used only indices at most $L$ or at least $C-L$, since $N/128\le L$. The triples therefore avoid every previously assigned label.

\newpage
\regbody
\subh{Balancing the core}
All remaining gaps have even size. Fill them with the unused ordinary pairs. The counts match because the number of slots initially equaled the number of labels and every reservation used distinct labels. Keep the row assignments from Section 4.

Assign the core labels and the entries in the short, deficient and helper columns in any order consistent with their reservations. The load of a core vertex is its weight from labels assigned so far. It has at most $h$ core contributions and at most $2D$ from these columns. Thus every load lies between $0$ and $(h+2D)N$. Include the adjustment columns without swaps. Each pair adds at most four to the difference between any two loads, so the spread is at most $(h+2D)N+4R$.

For each untouched full column, put any one of its labels on the outside vertex. Give the remaining labels in decreasing order to core vertices in increasing order of load. If two loads differ by $x\ge0$ and the increments differ by $y\ge0$ in the opposite order, the new gap is $|x-y|\le\max(x,y)$. Since $y\le N$, the spread bound persists.

Let $W$ be the largest load before swaps. For each $v\in V(H)$ the required increase to reach $W+\gamma(v)$ is nonnegative and at most
\[
 (h+2D)N+4R+h < 4BN < 2048 BP.
\]
Here $h+2D\le3B$, $4R+h<BN$ by (1) and Section 5, and $P>N/512$. Divide the increase by $P$. Use as many copies of $P$ as the quotient and represent the remainder in binary. Perform the corresponding swaps of Section 4. The prescribed weights follow because each swap affects only its designated vertex.

The core is properly colored and every core weight exceeds every outside weight by Section~1. We have at most $1+u$ nonisolated outside weights and at most $z$ others. When the degree condition holds, $z=u=0$, so the ordinary chromatic number is attained. This proves Theorem 1. \hfill$\square$

\heading{Consequences}{7\enspace Consequences}
\subh{Bipartite graphs}
Take $H$ edgeless. Under (1), deleting $D$ edges of $K_{h,n}$ leaves a graph with $\lat=2$ exactly when every vertex on the side of size $n$ retains at least $\lfloor h/2\rfloor$ neighbors. This answers Lau's question~\cite[Problem 3.1]{I} for this family.

\panel{\lbl{One more deletion.} In $K_{4,n}$ remove two edges at one vertex on the large side. Its remaining degree is two, so two weights suffice. Delete one more of its edges and precisely three weights are needed by Theorem 1 with $u=1$ and $z=0$. Both assertions hold whenever (1) holds for $h=4,D=3$. The appendix gives a direct proof for $n=6$.}

\newpage
\smallbody
\subh{Isolates and leaves}
If $u=0$ the exact value is $q+1+z$. If $z=0$ and $u=1$ it is $q+2$. Suppose now that $z>0$, $h\ge4$ and $Y$ contains a leaf. We can reduce the upper bound by one.

Give only $z-1$ isolates the top labels and recompute $N=N_*-z+1$. Choose $\varepsilon\in\{1,2\}$ so that $S$ is even, for either parity of $t$. Give the remaining isolate $S$ and reserve $N$ for the core if $\varepsilon=2$. The available high offsets are now $1,\ldots,A$.

For odd $t$ the column assignments in Section 3 are unchanged. For even $t$ the same tight columns work because their positive offsets lie in $1,\ldots,A-1$. The total deficit becomes $A(A+1)/2$, still within the bound of Section 3. At most three initial core slots are needed before handling $C$, and the parity argument in Section 6 still applies. The leaf is in a short column of size two and has weight $2C=S$, shared with the isolate.

Thus for $3\le h\le5$ the lower bound in Theorem 1 is always attained. For $h=3$ no positive degree is below the threshold, and for $h=4,5$ only degree one is. For larger $h$ the bounds can leave a gap when several short sizes occur.

\subh{Scope and prior results}
For an edgeless core with $D=0$, the two-weight result is known for all complete bipartite graphs~\cite[Theorem 3.1]{LSS}. For a complete core with $D=0$, the graph is an amalgamation of $n$ cliques of order $h+1$ along a common clique of order $h$,
\[
 K_h\vee nK_1=A(nK_{h+1},K_h).
\]
For $n\ge2$ its exact value $h+1$ follows from Lau and Shiu~\cite[Theorems 2.4 and 2.11]{LS}, using Theorem 2.4 for odd $h$ and Theorem 2.11 for even $h\ge4$.

Lau's connectivity and cycle-rank conjecture~\cite[Conjecture 3.1(b)]{Lau} asks for the existence of graphs with specified parameters. The public constructions~\cite{A7,A64,A14} address that question. Here the core, its coloring and every surviving cross edge are prescribed. For fixed $H$ and any $0<c<\sqrt{h+1}/16$, condition (1) allows every $D\le c\sqrt n$ for all sufficiently large $n$.

{\footnotesize
\pdfbookmark[1]{References}{bib}}

\newpage
\smallbody
\setlength{\parskip}{4pt}
\heading{Examples and checks}{Appendix\enspace Examples and computational checks}
\subh{Two ten-vertex graphs}
Write $X=\{x_1,\ldots,x_4\}$ and $Y=\{y_1,\ldots,y_6\}$ for the two sides of $K_{4,6}$. For $d=2,3$, delete $x_i y_1$ for $1\le i\le d$ to obtain $G_d$. Both examples lie outside the range of (1). The following labels and lower bounds prove their exact values directly.

An interior entry is the label of $x_i y_j$. A dash indicates a missing edge. The right and bottom margins give the vertex labels. To find a weight, add the corresponding row or column, including the vertex label.

\medskip
\noindent \begin{minipage}[t]{0.487\linewidth}
\centering
{\sffamily\bfseries\color{teal} $G_2$\enspace Two deletions\par}
\medskip
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{c rrrrrr r}
\toprule
 & $y_1$ & $y_2$ & $y_3$ & $y_4$ & $y_5$ & $y_6$ & $\color{teal} f(x_i)$\\
\midrule
$x_1$ & -- & 28 & 3 & 27 & 6 & 7 & 29\\
$x_2$ & -- & 10 & 31 & 21 & 11 & 8 & 19\\
$x_3$ & 32 & 4 & 20 & 2 & 14 & 23 & 5\\
$x_4$ & 25 & 13 & 16 & 12 & 18 & 15 & 1\\
\midrule
$\color{teal}f(y_j)$ & 22 & 24 & 9 & 17 & 30 & 26 &\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.487\linewidth}
\centering
{\sffamily\bfseries\color{teal} $G_3$\enspace Three deletions\par}
\medskip
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{c rrrrrr r}
\toprule
 & $y_1$ & $y_2$ & $y_3$ & $y_4$ & $y_5$ & $y_6$ & $\color{teal} f(x_i)$\\
\midrule
$x_1$ & -- & 26 & 24 & 22 & 5 & 12 & 8\\
$x_2$ & -- & 1 & 28 & 4 & 15 & 29 & 20\\
$x_3$ & -- & 27 & 7 & 30 & 16 & 14 & 3\\
$x_4$ & 11 & 9 & 25 & 17 & 19 & 10 & 6\\
\midrule
$\color{teal}f(y_j)$ & 18 & 23 & 2 & 13 & 31 & 21 &\\
\bottomrule
\end{tabular}
\end{minipage}
\par\medskip
\textbf{Two deletions.} The entries of the first table are $1,\ldots,32$ once each. Every row sums to $100$ and every column to $79$. Since the graph contains an edge, $\lat(G_2)=2$.

\textbf{Three deletions.} The entries of the second table are $1,\ldots,31$ once each. All rows sum to $97$. The first column sums to $29$ and each remaining column to $86$, so $\lat(G_3)\le3$.

In a two-weight labeling of $G_3$ all six vertices in $Y$ would have the same weight, since they share the neighbor $x_4$. Their total uses $27$ distinct labels. Their common weight would therefore be at least
\[
 (1+\cdots+27)/6=63.
\]
Yet $y_1$ is a leaf and can weigh at most $31+30=61$. Hence $\lat(G_3)=3$.

\subh{Checks at two scales}
A Python implementation used shorter lists of increments on $96$ inputs, with the isolate--leaf modification checked on $14$ of them. A separate implementation used the full lists on two graphs satisfying (1). In both graphs exactly two cross edges were deleted at the same outside vertex.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Core & $n$ & Labels checked & Distinct weights\\
\midrule
Three independent vertices & $37{,}748{,}736$ & $150{,}994{,}945$ & 2\\
Four vertices with one edge & $67{,}108{,}866$ & $335{,}544{,}333$ & 3\\
\bottomrule
\end{tabular}
\end{center}
The programs checked bijectivity and vertex weights. These finite tests play no role in the proof of Theorem 1.

{\small\textbf{Disclosure.} AI systems developed the argument, drafted the text, searched for related work and wrote the code. A separate AI agent checked an earlier draft and identified additional references. This work has not undergone human peer review or formal verification.\par}
\end{document}